\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{HTML}{154F65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Dimension-free online PCA from one played product},pdfauthor={Kunal Tyagi}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Reg}{\mathcal R}
\newcommand{\ii}{\mathrm i}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lgp}{\log_+}

\allowdisplaybreaks[1]
\title{\bfseries Dimension-free online PCA\\from one played product}
\author{Kunal Tyagi\\[2pt]\small\href{mailto:hello.jay.tyagi@gmail.com}{\texttt{hello.jay.tyagi@gmail.com}}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a one-pass algorithm for online principal component analysis on a fixed sequence of positive semidefinite matrices of trace at most one. On each round it plays one real unit vector $e_t$ and observes only $A_t e_t$. It stores $O(n)$ real numbers and has expected regret $O(\sqrt T)$ against the best fixed unit vector, uniformly in the dimension and the ranks of the gains. This matches the full-information minimax order. We use occasional plays to estimate the scale of the cumulative matrix and to form a Gaussian starting vector. A complex power of its covariance turns the price of initialization into a directional logarithm. The deficit of the new comparator on earlier rounds pays for directions missing from the sketch. A reverse calculation shows that sparse Gaussian updates suffice to control the other directions. The result is for oblivious inputs and exact real arithmetic. Tuned real Oja iteration outperformed the proposed algorithm on all six short synthetic streams.
\end{abstract}

\section{Result and access model}

Fix integers $n\ge2$ and $T\ge1$. An oblivious adversary fixes real symmetric matrices $A_1,\ldots,A_T\succeq0$ with $\tr A_t\le1$. Define
\[
 S_t=\sum_{i=1}^t A_i,\qquad \lambda_t=\lambda_{\max}(S_t),\qquad S_0=0.
\]
Before seeing $A_t$, a learner chooses a real unit vector $e_t$. Its only observation is the vector $A_t e_t$. Its reward is $e_t^\top A_t e_t$. We study the signed regret
\[
 \Reg_T=\lambda_T-\sum_{t=1}^T e_t^\top A_t e_t .
\]
It can be negative. The entire stream is fixed before all learner randomness. The horizon is known.

\begin{theorem}\label{main}
There is a randomized learner with one played product per round, $O(n)$ real storage and
\[
 \sup_{A_1,\dots,A_T}\E\Reg_T\le C\sqrt T
\]
for a universal constant $C$. Every learner, even with full information after each play, has worst expected regret at least $\sqrt{T/12}$.
\end{theorem}

The algorithm uses a constant number of real vectors, real arithmetic, elementary scalar functions and continuous random draws. Expected amortized work beyond the product is $O(n)$ per round, including Gaussian generation. Phase rejection takes a constant expected number of proposals per epoch. There are $O(\log(eT))$ total threshold changes. No past gain is accessed again. We give no finite-precision, small-constant, adaptive-adversary or high-probability claim. Rank one in the comparator means a single direction. The input matrices can have full rank.

For the lower bound, take independent fair choices of the first two coordinate projectors. A learner earns at most $1/2$ per round in conditional expectation. The best fixed direction earns $(T+|Z|)/2$, where $Z$ is a sum of $T$ independent fair signs. Since $\E Z^2=T$ and $\E Z^4\le3T^2$, interpolation gives $\E |Z|\ge\sqrt{T/3}$. Averaging fixes an oblivious stream for the learner. This standard argument also explains the unrestricted benchmark~\cite{nie}.

\subsection{What changes relative to existing methods}

Dense projected gradient ascent already gives the order $\sqrt T$ under this trace assumption~\cite{nie}. It updates a density matrix using the whole gain. A real Oja iteration stores one direction and uses the played product. Buzaglo, Garber, Hazan and Shamir (BGHS)~\cite[Algorithm~3 and Theorem~4]{bghs} randomize a single learning rate and prove $O(\sqrt{T(1+\log n)(1+\log T)})$ at rank one. Section~6 of BGHS asks whether the logarithms can be removed. Theorem~\ref{main} answers the expected-regret part for one played direction and trace at most one. BGHS allow arbitrary current products in their general model. Their Algorithm~3 already uses only the played columns. The learner here maintains a complex state and uses real actions. Its update lies outside the class of real Oja iterations with a single fixed scalar step.

Here is the specific difficulty. A uniform initial vector has overlap of order $n^{-1/2}$ with a distinguished direction. Comparing logarithmic growth to that direction can cost order $\log n$ before dividing by the learning rate. Starting from a sketch of past data seems dangerous too. The next leading vector can lie completely outside that data.

Our comparison on an interval $(s,u]$ targets $\lambda_u-\lambda_s$. If $v$ is a top unit eigenvector of $S_u$, then
\begin{equation}\label{identity}
 \lambda_u-\lambda_s=v^\top(S_u-S_s)v-\underbrace{(\lambda_s-v^\top S_s v)}_{\delta}.
\end{equation}
A direction poorly represented in the previous data can have a large $\delta$. We turn the initialization penalty into a quadratic form in $v$ and subtract $\delta$ before bounding it. This is what permits a comparison across incompatible intervals without paying for every ambient direction.

A second difficulty is that the Gaussian sketch, scale estimates and complex update appear to require simultaneous products. We assign each round to a single use. Two kinds of sparse observations play different roles. The first are used to estimate the past, and we can pay for their entire count. The second inject new directions into the current state. We pay only a fraction of the comparator's gain for these rounds. Section~\ref{reverse} shows why the missing products do not destroy the growth comparison.

\section{The algorithm}\label{alg}

Let $h=1/(8\sqrt T)$, $J=\lfloor(\log_2 T)/16\rfloor$ and
\[
 L_j=T2^{j-J}\quad(0\le j\le J).
\]
In particular $T^{15/16}\le L_0<2T^{15/16}$. Draw two independent real standard normal vectors $b_1,b_2$ once. Initialize two real accumulators $y_1,y_2$, a real sketch $p$ and a complex state $x$ to zero. Start in epoch $j=0$. Norms are Euclidean for vectors and spectral for matrices unless otherwise indicated.

\paragraph{At the beginning of an epoch.}
Set $x=p$ by copying, leaving $p$ unchanged. Write $L=L_j$, $r=1/\sqrt L$. Draw a single phase $\theta\in(-\pi/2,\pi/2)$ for this epoch. Put $z=r e^{\ii\theta}$ and $a=r\cos\theta$. Its density is
\begin{equation}\label{tiltedlaw}
 d_r(\theta)=\frac{2\cos^2\theta}{\pi}
             \frac{1+8r^2/a}{1+32r/\pi}.
\end{equation}
Uniform proposals accepted with probability $(\cos^2\theta+8r\cos\theta)/(1+8r)$ suffice.

\paragraph{Each round.}
Draw one independent outer label, with probabilities $h,h,h,1-3h$ for probe 1, probe 2, sketch and live respectively. A request to use a real vector $g$ means playing $g/\|g\|$ and recovering $A_tg$ by multiplying the observed product by $\|g\|$. Gaussian vectors vanish with probability zero. Any fixed unit play may be used on that null event.
\begin{enumerate}
\item For probe $i$ use $b_i$ and update only $y_i\leftarrow y_i+A_t b_i/h$.
\item On a sketch round use a fresh real standard normal $g$ and update only $p\leftarrow p+A_tg/\sqrt{hT}$.
\item On a live round, independently with probability $r$, use a fresh real standard normal $g$ and update only $x\leftarrow x+A_tg/\sqrt T$. Call this a drive.
\item On the remaining live rounds, called normal rounds, use the following update. At $x=0$ play any real unit vector and keep the state zero. Otherwise put $w=x/\|x\|$, draw $\zeta$ uniformly on the complex unit circle and form $V_w(\zeta)=\gamma e$ from Lemma~\ref{lift}. Play the real unit vector $e$ and set
\begin{equation}\label{update}
 x\leftarrow x+(e^z-1)\|x\|\gamma A_t e .
\end{equation}
\end{enumerate}
All fresh randomness is independent. The symbol $e^z$ denotes the exponential. There is only one play and one observation in each branch.

\paragraph{After the round.}
Set $q_t=(\|y_1\|^2+\|y_2\|^2)^{1/2}$. While $j<J$ and $q_t\ge L_j$, increase $j$ by one. If it changed, begin the resulting epoch on the next round. Skip empty epochs. The first crossing matters even if a later norm decreases.

For analysis let $\tau_{-1}=0$, $\tau_J=T$ and, for $j<J$, let $\tau_j$ be the first $t$ with $q_t\ge L_j$, or $T$ if none. We study the nonempty intervals $(s,u]=(\tau_{j-1},\tau_j]$.

\subsection{A real action with an analytic update}

We need one real action to serve two purposes. Its second moment must reproduce the reward of the complex state, while its product must extend analytically to the disk with the correct update at the center. Two scalar Blaschke factors give both properties in the real plane spanned by the real and imaginary parts of $w$. This restriction to a plane places no rank restriction on $A_t$.
\begin{lemma}\label{lift}
For every unit $w\in\C^n$ there is a vector function $V_w$ analytic on a neighborhood of the closed unit disk with $V_w(0)=w$. On the circle it factors as $\gamma e$ with $e$ real unit and $|\gamma|^2\le3$. For the uniform circle law,
\[
 \E ee^\top=\Rea(ww^*),\qquad \E V_w=w,\qquad
 \E V_w V_w^*\preceq3\Rea(ww^*).
\]
\end{lemma}
\begin{proof}
Choose a unit scalar $\omega$ so that $w/\omega=s_0 f_1+\ii b f_2$ with orthogonal real unit axes $f_1,f_2$, $s_0\ge b\ge0$ and $s_0^2+b^2=1$. Take $\omega^2$ to be the phase of $w^\top w$, using one at zero. If $b=0$ take $V_w=w$. Otherwise set
\[
 H=\sqrt{1+2s_0^2},\quad p_\pm=(s_0\pm b)/H,\quad
 B_c(\zeta)=\frac{c-\zeta}{1-c\zeta}\ (c<1),\quad B_1\equiv1,
\]
\[
 V_w(\zeta)=\frac{\omega H}{2}
 \left[(B_{p_-}+B_{p_+}) f_1+
 \frac{B_{p_-}-B_{p_+}}{\ii}f_2\right].
\]
Both parameters belong to $[0,1]$ and substitution gives the required center. On the circle the two factors are unit scalars. Factoring out their common half-angle leaves the cosine and sine of their half-difference. Thus $|\gamma|=H$ and the real action can be obtained by normalizing the larger of the real and imaginary parts and setting $\gamma=e^\top V_w$.

For $c<1$, $B_c=c-(1-c^2)\sum_{\ell\ge1}c^{\ell-1}\zeta^\ell$. Orthogonality of circle monomials gives
\[
 \E B_{p_-}\overline{B_{p_+}}=1-\frac{(p_--p_+)^2}{1-p_-p_+}=1-2b^2.
\]
At $p_+=1$ this holds directly as $p_-=0$. The value is real. The expected projector therefore has diagonal $s_0^2,b^2$ and zero off-diagonal on the two axes. Center evaluation gives the first moment of $V_w$, and $|\gamma|^2\le3$ gives the matrix inequality.
\end{proof}

\section{The analytic comparison with a matrix prior}\label{prior}

Let $F(z)$ be a product of factors $K_t(z)=I+(e^z-1)A_t$, in chronological application order, on a fixed subset of rounds. The empty product is $I$. Since $0\preceq A_t\preceq I$, scalar convexity gives
\begin{equation}\label{contract}
 K_t(z)^*K_t(z)\preceq I+(e^{2\Rea z}-1)A_t.
\end{equation}
In particular the product is contractive on the imaginary axis. Let $\E_0$ average over the base phase density $2\cos^2\theta/\pi$, and write $\lgp x=\max(0,\log x)$ with value zero at zero. This density is used in the proof. The algorithm samples \eqref{tiltedlaw}.

\begin{lemma}[Directional cost of a prior]\label{interp}
For $0\prec Q\preceq I$, a unit vector $v$, $r>0$ and $\beta=2/(\pi r)$,
\begin{equation}\label{priorineq}
 v^* F'(0)v\le
 \E_0\frac{\lgp\|F(z)Q^{1/2}\|}{a}+\beta v^*\log(Q^{-1})v .
\end{equation}
Here $F'(0)$ is the sum of the matrices in the product.
\end{lemma}
This is a form of Hirschman's interpolation inequality~\cite{sbt}. In strip coordinates $z=r\tan(\pi w/4)$ the matrix factor is $Q^{w/2}$. We include a disk proof to specify the derivative, phase and endpoints.
\begin{proof}
If a scalar analytic function $h_0$ has $h_0(0)=1$, modulus at most one on the imaginary diameter of the right half-disk of radius $r$, and continuous arc majorant $f$ for $\log|h_0|$ vanishing at the two endpoints, then
\[
 \Rea h_0'(0)\le\frac{2}{\pi r}\int_{-\pi/2}^{\pi/2}f(\theta)\cos\theta\dd\theta
 =\E_0[f(\theta)/a].
\]
Indeed reflect the boundary data oddly about the imaginary axis and take its Poisson extension to the full disk. This harmonic function is zero on the diameter and dominates $\log|h_0|$ on the right half by subharmonicity. Both sides vanish at zero. Differentiating from the right gives the displayed factor by the disk Poisson kernel.

For $0<b<1$ take
\[
 h_0(z)=v^* F(z)Q^{\alpha_b(z)}v,\qquad
 \alpha_b(z)=\tfrac2\pi\arctan(bz/r).
\]
The branch at zero is analytic through the closed disk. On the diameter the matrix power is unitary. On the arc use $f=\lgp\|F(z)Q^{\alpha_b(z)}\|$. The real part of $\alpha_b$ is nonnegative there and tends to $1/2$ on the open arc as $b\uparrow1$. In fact twice the real part of $\arctan(be^{\ii\theta})$ is the argument of $1-b^2+2\ii b\cos\theta$. Imaginary powers preserve the norm on the right. Bound \eqref{contract} gives $0\le f/a\le T$, so dominated convergence applies. Finally $\alpha_b'(0)=2b/(\pi r)$, giving \eqref{priorineq}.
\end{proof}

\section{One epoch with only the played product}\label{epoch}

Condition on all outer labels and the two vectors $b_1,b_2$. Call these the outer data. They determine the schedule, the input being fixed. They leave every Gaussian sketch increment, every drive coin and direction, the phase and every circle draw unconditioned. In particular we do not condition on previous rewards or on the realized sketch value. The same sketch contributes to several epochs, but our expectation estimates are marginal for each epoch.

Fix a nonempty $(s,u]$ and write
\[
 P=\frac1{hT}\sum_{\substack{t\le s\\\text{sketch}}}A_t^2,\qquad
 D=\frac{\#\{\text{sketch rounds through }T\}}{hT},\qquad
 Q=\frac{P+\eps I}{2+D},\qquad \eps=(eT)^{-3}.
\]
Thus $\tr P\le D$, $0\prec Q\preceq I$, and the starting state is a centered real Gaussian with covariance $P$. Neither $Q$ nor $D$ is needed by the learner. Given the outer data, fix a mask indicating the live rounds which are drives. Let $F(z)$ use only the normal rounds in the interval and $G_t(z)$ only the normal rounds strictly after $t$ in it. The mask is independent of the phase.

\subsection{The potential measured against actual rewards}

Put $V(x)=\tfrac12\log(1+\|x\|^2)$. Let $G(\theta)$ be the conditional expected total reward on normal rounds for this phase and mask. Write $V_{\rm end}$ for the final potential before any reset. First,
\begin{equation}\label{upperpot}
 \E[V_{\rm end}\mid\theta,\text{mask},\text{outer}]
 \le \tfrac12\log(1+D)+\tfrac12+(a+8r^2)G(\theta).
\end{equation}
For a nonzero state set $w=x/\|x\|$, $\bar g_t=w^*A_t w$ and $c=e^z-1$. On a normal round, $\bar g_t$ is the conditional mean reward by Lemma~\ref{lift}. Jensen's inequality for the logarithm and $\log(1+y)\le y$ bound the expected increase by
\[
 \frac{\|x\|^2}{1+\|x\|^2}
 \left(\Rea c+\tfrac32|c|^2\right)\bar g_t\le(a+8r^2)\bar g_t .
\]
Indeed $\E\|A_t V_w\|^2\le3\bar g_t$ by $A_t^2\preceq A_t$, $|c|\le 2r$ and $\Rea c\le a+2r^2$. At zero the state stays zero. On a drive the fresh independent normal adds at most $\tr(A_t^2)/(2T)\le1/(2T)$ in expected potential. The starting expectation is at most $\tfrac12\log(1+D)$. This proves \eqref{upperpot}.

\subsection{From the random real play to a linear product}

For the lower estimate replace each normal update by its ideal linear counterpart $x\mapsto K_t(z)x$, leaving drives unchanged. To see that this can only decrease expected terminal potential, first fix all Gaussian vectors in the sketch and drives. Work backwards from the last normal round. After the current replacement point the map to the end is complex affine, with a fixed translation from the drives. At the current round \eqref{update} is the boundary value of a holomorphic vector map with center $K_t(z)x$. The terminal function $\frac12\log(1+\|Y\|^2)$ of this holomorphic vector is subharmonic, since it is the log norm after adjoining a constant coordinate. The circle average therefore dominates the center. At zero the replacement is an identity. Iterating the conditional comparison in reverse order avoids any requirement that the choice of axes depend analytically on earlier states.

Now integrate out the Gaussian vectors. The ideal terminal state is a centered complex-valued Gaussian with covariance
\begin{equation}\label{cov}
 C=FPF^*+W,\qquad W=\frac1T\sum_{t\ {\rm drive}}G_t A_t^2 G_t^* .
\end{equation}
It need not be circular. Projecting onto a leading covariance direction gives a complex scalar whose real or imaginary part has variance at least $\|C\|/2$. For a real standard normal $\xi$, $\E\log\min(1,\xi^2/2)>-\infty$. Hence
\begin{equation}\label{lowerpot}
 \E[V_{\rm end}\mid\theta,\text{mask},\text{outer}]
 \ge\tfrac12\log(1+\|C\|)-C_0
\end{equation}
with an absolute $C_0$, also when $C=0$.

\subsection{Why occasional drives suffice}\label{reverse}

The sketch may have a kernel containing the leading direction of $F^*F$. The artificial $\eps I$ in the proof must be paid for by actual operations.
\begin{lemma}\label{reverselemma}
For fixed outer data and angle, averaging over independent drive coins gives
\[
 \E_{\rm mask}\lgp\|FQ^{1/2}\|
 \le \tfrac12\E_{\rm mask}\log(1+\|C\|)+C_1
\]
for an absolute $C_1$.
\end{lemma}
\begin{proof}
Reveal the live rounds backwards. Keep two proof scalars $Z=M=1$ initially. Before revealing the coin at $t$, $w_t=\|G_t A_t\|$ is known. On a normal round add $(e^r-1)w_t$ to $Z$. On a drive set $M\leftarrow\max(M,w_t)$. By the triangle inequality $\|G_t\|\le Z$ before each coin, since $|e^z-1|\le e^r-1$. Thus $w_t\le Z$. At the end $M^2\le1+T\|W\|$ by \eqref{cov}.

Write $Y=Z/M$ and $x_0=w_t/M\le Y$ before a coin. The conditional expected increment of $Y$ is
\[
 (1-r)(e^r-1)x_0-rY(1-1/\max(1,x_0)).
\]
Since $(1-r)e^r\le1$, the first term is at most $rx_0$. For $x_0\le1$ this suffices, and for $x_0>1$ the subtracted term is at least $r(x_0-1)$. Thus $\E_{\rm mask}Y_{\rm end}\le1+rT$ and
$\|F\|\le Y_{\rm end}\sqrt{1+T\|W\|}$.
Both $\|FPF^*\|$ and $\|W\|$ are at most $\|C\|$. Consequently
\[
 \lgp\|FQ^{1/2}\|\le\tfrac12\log(1+\|C\|)
       +\log(1+\sqrt{\eps T}\,Y_{\rm end}).
\]
Jensen and $\eps=(eT)^{-3}$ bound the expectation of the second term by a constant.
\end{proof}

\subsection{The comparison for a complete epoch}\label{epbound}

Apply Lemma~\ref{interp} for each fixed mask and a fixed unit vector $v$ given the outer data. Average over masks. Lemma~\ref{reverselemma} applies at each fixed phase and \eqref{lowerpot}--\eqref{upperpot} compare the result to the real plays. The identities
\[
 \E_0[1/a]=4/(\pi r),\qquad
 \E_0[(1+8r^2/a)G(\theta)]=(1+32r/\pi)\E_{d_r}G(\theta)
\]
explain the density in \eqref{tiltedlaw}. They do not pull a phase-dependent gain out of an expectation.

Let $\bar G$ denote the expected sum of actual normal rewards given only the outer data. Let $N_{\rm out}$ count the non-live rounds of the interval. The derivative on the left of \eqref{priorineq} averages to $(1-r)\sum_{t\ {\rm live}} A_t$ as a matrix. Its quadratic form loses at most $N_{\rm out}+r\lambda_u$ relative to the full interval. We charge a fraction of the fixed comparator value for drives, which can be much smaller than the number of drives.

Take $v$ to be a leading unit vector of $S_u$ and let $\delta$ be as in \eqref{identity}. With $B=\beta v^\top\log(Q^{-1})v-\delta$ we obtain
\begin{equation}\label{ep}
 \lambda_u-\lambda_s\le(1+32r/\pi)\bar G+B+
 C_2\frac{1+\log(1+D)}{r}+N_{\rm out}+r\lambda_u.
\end{equation}
If $B'$ is any nonnegative upper bound on $B$, dividing by $1+32r/\pi$ and using $\lambda_u-\lambda_s\le\lambda_u$ gives
\begin{equation}\label{charge}
 \lambda_u-\lambda_s-\bar G
 \le B'+C_3\left(r\lambda_u+\frac{1+\log(1+D)}r\right)+N_{\rm out}.
\end{equation}
This step controls a possible surplus of actual reward. It does not assume $\bar G\le\lambda_u$.

\section{The schedule and the previous comparator}\label{schedule}

We now remove conditioning on the outer data. This is where the trace bound replaces dimension. For $\ell=1,2,3$ let $\widehat S_{\ell,t}$ be $1/h$ times the sum up to $t$ on the corresponding probe or sketch labels. Then $y_i=\widehat S_{i,t}b_i$ for $i=1,2$. Define
\[
 E=\max_{\ell,t}\|\widehat S_{\ell,t}-S_t\|,\qquad
 R=\frac1T\sum_{i=1}^2 b_i^\top\widehat S_{i,T}b_i .
\]
All matrices here are for analysis. The algorithm stores the two products.

\paragraph{Why two probes?}
A leading direction can be large while its projection onto a Gaussian probe is small. At a fixed crossing, missing by a factor $x$ requires a standard normal coordinate of size $O(1/x)$. A single probe would give an $O(1/x)$ tail by this argument, which cannot be integrated to give a constant. Two independent probes give a $\chi^2_2$ small-ball probability of order $x^{-2}$. The initial scale also keeps the sampling error small. Since $h=1/(8\sqrt T)$, the second-moment estimate below gives $\E E^2/L_0^2=O(T^{3/2-30/16})=O(T^{-3/8})$. The larger scale is also used in bounding the directional cost.

\begin{lemma}\label{scale}
We have $\E E^2\le12T/h$, $\E R^2=O(1)$ and $\E D=1$. For each epoch with endpoint $u=\tau_j$,
$\E\lambda_u=O(L_j)$. For a nonempty epoch $j>0$ starting at $s$,
\begin{equation}\label{lowerscale}
 R>0,\qquad \frac{L_j^2}{4TR}\le\lambda_s+E .
\end{equation}
\end{lemma}
\begin{proof}
For each fixed label, $\widehat S_{\ell,t}-S_t$ is a martingale in Frobenius normed matrix space. Independent centered increments give terminal expected squared Frobenius norm at most $\sum_t\tr(A_t^2)/h\le T/h$. Apply Doob's $L^2$ inequality to the norm, dominate the spectral norm by the Frobenius norm and sum over labels. The labels within a round need not be independent.

For a fixed positive matrix $M$, $\E(b_i^\top M b_i)^2=(\tr M)^2+2\tr M^2\le3(\tr M)^2$. Conditional on labels the trace of $\widehat S_{i,T}/T$ is at most the corresponding count divided by $hT$. This normalized binomial count has mean one and second moment at most $1+1/(hT)\le9$. This proves the moment statements.

For the final epoch the upper estimate is immediate. Otherwise put $L=L_j$ and take $x\ge1$. If $\lambda_u>xL+1$, the first time $t$ at which the true optimum reaches $xL$ exists and is strictly before $u$, since each increment is at most one. This $t$ is deterministic for the given input. If it does not exist the event is empty. On $E\le xL/2$ both probe sums at $t$ have largest eigenvalue at least $xL/2$. But $q_t<L$. Conditional on the labels, project the two independent Gaussian probes onto the respective leading directions of those sums. The probability that their two squared coordinates sum to less than $4/x^2$ is at most $2/x^2$. It follows that
\[
 \PP(\lambda_u>xL+1)\le2/x^2+4\E E^2/(xL)^2=O(x^{-2}),
\]
since $L\ge T^{15/16}$. Integrating proves the expectation claim. No Gaussian law is asserted at a random hitting time.

At the start of a nonempty later epoch the previous threshold was crossed, so $q_s^2\ge L_j^2/4$. Each sampled sum $M_i=\widehat S_{i,s}$ satisfies
$M_i^2\preceq(\lambda_s+E)M_i$ and $M_i\preceq\widehat S_{i,T}$. Hence $q_s^2\le(\lambda_s+E)TR$, proving \eqref{lowerscale}.
\end{proof}

\subsection{The directional logarithm}

For every epoch put
\[
 H=3\log(eT)+\log(2+8\sqrt T).
\]
Since $D\le1/h$, we have $\log(Q^{-1})\preceq H I$. For the first epoch use $B'_0=\beta H$ in \eqref{charge}. Applying that estimate without refinement at every scale would reintroduce a logarithm at the largest scale.

\begin{lemma}\label{credit}
For each $j>0$ there is a nonnegative upper bound $B'_j$ for $B$ on nonempty epochs, set to zero for empty ones, satisfying
\begin{equation}\label{creditbound}
 \E B'_j\le C_4\sqrt{L_j}\log(eT/L_j).
\end{equation}
\end{lemma}
\begin{proof}
Fix a nonempty epoch and abbreviate $L=L_j$, $U=\widehat S_{3,s}$, $\lambda=\lambda_s$ and $m_0=L^2/(4TR)$. By matrix Cauchy--Schwarz,
\[
 P\succeq\frac{U^2}{T^2(1+D)} .
\]
Indeed for any vector $w$, the squared norm of the sum of the sketch vectors $A_t w$ through $s$ is at most their number times the sum of their squared norms. Use the upper count $hTD$ and then weaken $D$ to $1+D$. No commutativity of the gains is needed.

The logarithm is operator monotone on positive matrices. This follows by integrating $(1+t)^{-1}I-(M+tI)^{-1}$ over $t\ge0$ and using order reversal of the inverse. Thus
\[
 \log(Q^{-1})\preceq
 \log\left[(2+D)\left(\frac{U^2}{T^2(1+D)}+\eps I\right)^{-1}\right].
\]
On the spectrum of $U$ at or above $m_0/2$ the right side is bounded above by
\[
 H_1=\log\left(1+4(T/m_0)^2(1+D)(2+D)\right).
\]
On the rest it is bounded by $H$. Let $\Pi$ project onto that lower part. Since $\|U\|\le\lambda+E$ and $m_0\le\lambda+E$, spectral calculus for $U$ gives
\[
 \Pi\preceq \frac2{m_0}\big((\lambda+E)I-U\big),
 \qquad v^\top\Pi v\le \frac2{m_0}(\delta+2E).
\]
Here $v$ is the endpoint comparator from \eqref{identity}. This estimate does not require $U$ to have the same eigenvectors as $S_s$.

If $m_0\ge2\beta H$, subtracting $\delta$ absorbs its entire coefficient in the low part. Otherwise use the crude bound. Both cases give
\begin{equation}\label{gapbound}
 B\le B'_j=\beta H_1+\frac{4\beta H E}{m_0}
                +\beta H\,\ind_{\{m_0<2\beta H\}} .
\end{equation}
The term on the left is the directional price of the prior less the earlier deficit, exactly as in \eqref{ep}.

Substitution of $m_0$ and Jensen's inequality for $\log(1+R)$ and $\log(2+D)$ bound the expected $H_1$ term before multiplication by $\beta$ by $O(\log(eT/L))$. All terms are counted only on nonempty epochs. By Lemma~\ref{scale} and Cauchy--Schwarz, $\E[ER]=O(T^{3/4})$. Bound the last indicator by $2\beta H/m_0$. We conclude that
\[
 \E B'_j\le C_5\sqrt L
 \left(\log(eT/L)+\frac{HT^{7/4}}{L^2}
                      +\frac{H^2T}{L^{3/2}}\right).
\]
The second and third terms in parentheses are bounded uniformly because $L\ge T^{15/16}$ and $H=O(\log(eT))$. This proves \eqref{creditbound}.
\end{proof}

\subsection{Conclusion of the upper bound}

Sum \eqref{charge}, assigning zero charges to empty epochs. The left side telescopes to the full optimum less expected normal rewards. Every other reward is nonnegative. The expected total number of outer measurements is $3hT$. For each epoch the mean of $r\lambda_u$ is $O(\sqrt L)$ by Lemma~\ref{scale}. Also $\E\log(1+D)\le\log2$. Using Lemma~\ref{credit} and the first-epoch estimate gives
\[
 \E\Reg_T\le C_6\left(3hT+\sqrt{L_0}H+
           \sum_{j=0}^J\sqrt{L_j}\log(eT/L_j)\right)=O(\sqrt T).
\]
For the last sum use $\sum_{k\ge0}2^{-k/2}(1+k\log2)<\infty$. The initial term is $O(T^{15/32}\log(eT))=O(\sqrt T)$. All constants are independent of $n$. Probes, their products, the sketch, the complex state and temporary working directions take a constant number of $n$-vectors. This completes the proof of Theorem~\ref{main}.

\paragraph{Unknown horizon.}
As an immediate extension, start independent instances on consecutive blocks of planned lengths $1,2,4,\ldots$. Pad the unfinished last block with zero gains for analysis. The fixed optimum on the entire stream is at most the sum of the block optima. The geometric sum of square roots costs only a constant factor. Each block uses the same product model and can discard the previous state.

\section{Numerical checks and negative results}\label{num}

The resource bounds are mathematical. This section tests the calculations, the one-product interface and finite performance. We distinguish the initial experiment, which used more feedback, from a later experiment targeting Theorem~\ref{main}. Neither is evidence of practical superiority.

\subsection{Initial comparison with six products}

The original route used two products for the schedule, two for the real and imaginary parts of the state and two for a fresh circular complex Gaussian. That version multiplies by $K_t(z)$ directly and adds $A_t d_t/\sqrt T$ on every round with $d_t$ standard circular Gaussian. The running sum of these additions supplies its new starting vector. It uses the base phase density, exact cumulative probe products, and $J=\lfloor(\log_2 T)/4\rfloor$. We fixed the initial menu and comparisons for that method before seeing results. The preliminary derivation and all scores are in the archive.

At $n=16,T=512$, the scheduled version lost to resetting its sketch to zero on four of five streams. On the late signal its mean regret was $58.86$ versus $24.41$ with a zero reset. A separate implementation with independent seeds gave $52.53$ with standard error $2.82$ for the first quantity. The initial experiment also tested a single epoch and a fixed complex multiplier with a Haar start. The six-product method had the smallest mean regret on none of the streams.

Two programs checked the underlying analytic calculations on 550 segment pairs each. The first covered 5,599 matrix steps and 144 arc inequalities by 384-node quadrature. The largest normalized violation outside the noisy reconstruction test was $2.20\cdot10^{-10}$ against a threshold of $10^{-7}$. The second used adaptive integration for 66 arc comparisons and a separate high-precision harmonic check. The tests include singular covariances and noncommuting sums.

For a nonzero rank-one matrix one may recover $A$ from a generic action $e$ and $y=Ae$ by $yy^\top/(e^\top y)$. This shortcut is ill-conditioned. In a separate stress test with absolute product noise $10^{-12}$, the operator error reached $0.5$ at alignment $10^{-6}$ and nearly one at $10^{-8}$. All six noisy failures are retained. The algorithm of Theorem~\ref{main} uses no such division.

\subsection{Follow-up with the actual one-product rule}

For the first five rows of Table~\ref{table}, the input is a unit line projector in $\R^{16}$. Late signal cycles through axes 2 to 16 for 256 rounds, then stays on axis 1. Switch stays on axis 1 for 256 rounds and then axis 2. Rotation traverses angle $4\pi t/512$ in the first plane at zero-based time $t$. Axes cycles through all sixteen basis vectors. Tilt repeats four blocks of length 16 in the first plane, on the lines at angles $\pi/4,\pi/2,-\pi/4,\frac12\arccos(31/32)$, respectively. The mixed input uses $0.6$ times the late signal matrix plus $0.4$ times the rotating matrix.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Stream & Theorem~\ref{main} & Forced $J=2$ & Dense & Tuned Oja\\
\midrule
Late signal & $71.19\pm4.06$ & $83.15\pm5.79$ & $0.83$ & $11.39$\\
Switch & $9.15\pm4.20$ & $-50.27\pm8.29$ & $-221.79$ & $1.50$\\
Rotation & $-64.05\pm5.20$ & $-109.46\pm4.28$ & $-12.70$ & $-253.84$\\
Axes & $1.87\pm0.15$ & $2.34\pm0.18$ & $10.61$ & $0.00$\\
Tilt & $21.88\pm2.72$ & $9.26\pm3.30$ & $12.59$ & $-221.36$\\
Mixed & $50.74\pm2.72$ & $51.33\pm3.50$ & $11.20$ & $-63.30$\\
\bottomrule
\end{tabular}
\caption{Signed regret on 512 rounds. Lower is better. The two one-product columns show means and one standard error over 64 seeds. Dense reports conditional expected reward converted to regret. Oja reports the best mean over seven fixed steps tuned separately on each stream. It has a hindsight selection advantage.}\label{table}
\end{table}

The first two columns use realized rewards. At zero state the test plays a uniform direction. Every run used exactly 512 products, one on each played real unit vector. Dense Euclidean ascent starts at $I/16$ and projects the updated matrix onto the positive trace-one set in Frobenius norm at step $1/\sqrt{512}$. Real Oja uses a Haar initial direction and the grid $0,2^{-8},2^{-6},2^{-4},2^{-2},1,4$. For the original five streams their baseline results were retained. The archive includes all steps and standard errors. The theorem parameters yield $J=0$ at this horizon. The exploratory second column tests more restarts. Neither choice turned these finite trials into an overall win.

We also tested the actual first restart horizon $T=65{,}536$ with $n=4$. Alternate two rank-two trace-one matrices. The first places weights $0.8,0.2$ on axes 1 and 2. The second places them on a line at $30$ degrees in the first plane and axis 3. Six of eight seeds crossed the threshold. All restart times agreed with a separate sum of the labeled matrices, including two cases with no crossing. Each run used exactly $65{,}536$ played products. Mean regret was $517.58$ with standard error $46.65$.

\paragraph{A numerical exception.}
Testing Lemma~\ref{lift} on 512 circle nodes initially produced a first-moment error $0.00390625$. In the equal-axis case the computed $p_+$ fell one rounding unit below one. At the node $\zeta=1$ this changed $B_1=1$ to $-1$. The implementation now uses the endpoint convention within eight binary64 machine epsilons of one. The maximum tested moment error fell below $9\cdot10^{-11}$ and the recorded results on all six short streams were unchanged on rerun. A separate enumeration of all 1,024 masks on a ten-round stream gave a mean reverse ratio $2.667$ versus the bound $4.163$ rounded up. These finite checks cannot verify a universal rate or numerical stability.

\section{Prior work and open questions}

Warmuth and Kuzmin~\cite{wk} develop randomized online PCA with matrix updates. Nie, Kot{\l}owski and Warmuth~\cite{nie} establish the full-information benchmark used here. Garber, Hazan and Ma~\cite{ghm} address the cost of repeated eigendecompositions. The compressed leader method~\cite{ftcl} and sketches of matrix exponentials~\cite{carmon} use operations on accumulated gains. Only the current product on the real played direction is available in our model. Scalar bandit feedback~\cite{kn} gives still less information.

Stochastic PCA analyses~\cite{arora,al} address sampling from a distribution. Shamir~\cite{shamir} uses a data-dependent Gaussian starting vector in this setting. In adversarial online PCA, Garber~\cite{garber} relates Oja's iteration to multiplicative weights under common eigenvector assumptions. BGHS~\cite{bghs} control adversarial matrix products by analytic averaging and separate useful step scales. Here two probes select successive scales. The interpolation parameter carries earlier observations through a matrix prior. This specializes classical interpolation~\cite{sbt}. Equation~\eqref{gapbound} pays for the prior by comparison to the old optimum, and Lemma~\ref{reverselemma} accounts for the sparse new observations. The real action and its analytic extension are proved in Lemma~\ref{lift}.

Questions left open include multiple played directions with the optimal trace dependence, adaptive gains, confidence bounds in the same oracle model and a finite-precision analysis. For short streams the constants in the proof and the conservative schedule leave substantial room for improvement. Neither the comparison with a full-information lower bound nor the nature of the feedback implies a result for observation of the scalar reward alone.

\end{document}